\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local rigidity and sharp cubic stability of the Archimedean truncated dodecahedron}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathbb Q(f)}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}

\title{Local rigidity and sharp cubic stability of the Archimedean truncated dodecahedron}
\author{Contributed by Daniel Kanaan}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A polyhedron can appear to flex when the first two orders of its length errors vanish. We study labelled convex realizations of the truncated dodecahedron with planar facets. At the Archimedean realization the infinitesimal motion space modulo isometries has dimension four and every such motion extends to second order. We give a computer-assisted proof that the realization is locally rigid. Four reduced cubics generate every form of degree nine in four variables, as certified by exact arithmetic and a nonzero minor over a finite field. We obtain a uniform cubic lower bound for edge-length error in terms of distance to the congruence class. Intersecting moving facet planes yields a matching analytic arc with exact planarity. Consequently the sharp inverse exponent is $1/3$ and the rigidity order for analytic length potentials with positive curvature at equilibrium is three. A Lean supplement verifies the local estimates and the growth conditions in analytic coordinates on the quotient.
\end{abstract}

\section{The question and the result}
Adrian-Himmelmann, Winter and Zhang \cite[Sections 8.2 and 10.2--10.3]{awz}
identified this solid as an unresolved case in their study of edge lengths and facet coplanarity. They reported the vanishing of every projected quadratic form and numerical evidence of a higher obstruction. A small residual along a numerical path cannot decide local rigidity here. The issue is to control all four infinitesimal modes and possible transverse corrections simultaneously.

\paragraph{What is fixed?}
A decagon can change shape while remaining planar with all ten sides fixed. Requiring its diagonals to remain fixed would change the question. Here the 20 triangles and 12 decagons must remain planar, with their original vertex labels and incidences. Our unknowns include the positions of their supporting planes.

\paragraph{What is established here?}
The first-order modes and the failure of the quadratic test were known. The finite calculation below excludes a common direction of the four cubic obstructions. We then prove that moving away from the reduced equations cannot cancel this lower bound. Finally, we build a family of exactly planar configurations that attains the exponent. The test uses standard implicit reduction and polynomial linear algebra. Its application here relies on the particular cubic system of this realization.

Let $p=(p_i)_{i=1}^{60}$ be the reference positions, with centroid zero. A nearby admissible configuration $q$ has moving supporting planes. Each vertex stays on its prescribed planes and strictly inside all other supporting half-spaces. No angles or diagonals are prescribed. Write $\ell(q)$ for the vector of the 90 edge lengths and put
\[
 \delta(q)=\min_{R\in O(3),\,b\in\R^3}
 \left(\sum_i |Rq_i+b-p_i|^2\right)^{1/2},
 \qquad \eps(q)=\norm{\ell(q)-\ell(p)}_2 .
\]
We write $a\asymp b$ for two inequalities with positive uniform constants in a sufficiently small neighbourhood.

\begin{theorem}\label{main}
There is a constant $c>0$ such that $\eps(q)\ge c\delta(q)^3$ for all nearby admissible configurations. In particular, the reference is locally isolated modulo congruence at fixed edge lengths. There is a real analytic admissible arc $q(t)$ with
\[
 \delta(q(t))\asymp |t|,\qquad \eps(q(t))\asymp |t|^3 .
\]
Thus $1/3$ is the largest exponent $\alpha$ in a local estimate $\delta\le C\eps^\alpha$ at the reference. For
$E(q)=\sum_e e_e(\ell_e(q))$ with each $e_e$ analytic near $\ell_e(p)$, stationary there and with strictly positive second derivative there,
\[
 \min_{\delta(q)=\rho}\eps(q)\asymp\rho^3,\qquad
 \min_{\delta(q)=\rho}\bigl(E(q)-E(p)\bigr)\asymp\rho^6
\]
on the local admissible space. The rigidity order in the sense of \cite[Sections 4 and 9]{ght} is three.
\end{theorem}

This is a one-reference estimate. It implies neither global uniqueness nor an inverse estimate between arbitrary nearby configurations. The hypotheses on the facets are essential to the argument. We make no assertion about the unconstrained bar framework.

\paragraph{How to read the exponent.}
If the displacement is halved along a most weakly constrained family, an error proportional to its cube falls by a factor of eight to leading order. A solver stopping at a fixed tolerance can therefore report a visibly different shape. Section~\ref{example} gives finite, certified measurements for a particular family. The theorem does not assign a physical tolerance to an instrument.

\section{Coordinates and a local slice}
Set $f=(1+\sqrt5)/2$, $K=\K$ using the positive real embedding, and $\tau=1/(2+f)$. Start with the eight points $(\pm1,\pm1,\pm1)$ and the twelve cyclic permutations of $(0,\pm(f-1),\pm f)$, with independent signs. These are the vertices $v_i$ of a regular dodecahedron. For each oriented pair of neighbours at squared distance $4(2-f)$ take
\[
 p_{ij}=(1-\tau)v_i+\tau v_j .
\]
Join points with a common tail or reversed indices. The cut edges have length $f\tau$ times the original side by the pentagon diagonal ratio. The remaining segments have the same length since $1-2\tau=f\tau$. The resulting triangles and equiangular decagons are regular. The two cuts on each old edge are distinct and interior.

A supporting plane has equation $a_h\cdot y=1$. The triangle normals are proportional to $v_i$, and the decagon normals to cyclic permutations of $(0,\pm f,\pm1)$. Divide each direction by its positive maximum scalar product with the new vertices. The exact tests in the supplement check 60 distinct points, 20 planes with three incident points each, 12 with ten each, three incidences at each vertex, and strict inequalities elsewhere. All points lie on one sphere, so three distinct points are never collinear. Each proposed edge lies on two different supports and therefore is an edge of the convex hull. The count $2\cdot90=20\cdot3+12\cdot10$ exhausts the sides of these facets. Connectivity of the facet adjacency graph rules out further facets.

Each vertex lies on precisely three independent planes. Indeed the active normals at an extreme point of a full-dimensional polytope span the ambient space. Conversely, three noncollinear points on a plane avoiding zero are linearly independent. Intersecting triples of planes and reconstructing each plane from three of its vertices therefore give inverse analytic maps locally. Strict inequalities, nondegeneracy and the cyclic orders persist. The 32 plane vectors are local coordinates of dimension 96 before taking the quotient.

\subsection{Gauge A}
Write $q_i=p_i+u_i$ and let $b_h$ be the change of normal. For $x=(u,b)$ use the following centred measurements $F(x)$:
\begin{align*}
 &\tfrac12\bigl(|q_i-q_j|^2-|p_i-p_j|^2\bigr) &&(ij\text{ an edge}),\\
 &q_i\cdot(a_h+b_h)-1 &&(i\text{ incident to }h),\\
 &\sum_i u_i,\qquad \sum_i p_i\times u_i &&(\text{six gauge coordinates}).
\end{align*}
These give $90+180+6=276$ scalar rows in 276 variables. Under $y\mapsto Ry+d$ a normal $a$ becomes $Ra/(1+d\cdot Ra)$ whenever the denominator is positive. We only need this formula near the identity.

The derivative of the gauge along infinitesimal translations and rotations is block diagonal with blocks $60I$ and
$\sum_i(|p_i|^2I-p_i p_i^T)$. The second has quadratic form $\sum_i|\omega\times p_i|^2>0$ for $\omega\ne0$. Thus the implicit function theorem supplies a unique analytic local alignment. The six gauge equations have independent differentials even when restricted to the plane coordinates, since the six rigid directions lie in that space and the displayed blocks are invertible. The slice therefore has dimension $3\cdot32-6=90$. This dimension count is part of the mathematical proof. The Lean construction below uses only finite dimensionality.

This alignment attains $\delta$. Minimization first centres the positions and then takes place on a compact orthogonal group. Any limit of minimizing rotations as $q\to p$ fixes every labelled point and hence is the identity. Stationarity gives precisely the two gauge equations, so local uniqueness applies even when reflections are allowed in the minimum. On exactly planar configurations in the slice,
\begin{equation}\label{physical}
 \norm{x}\asymp\delta(q),\qquad \norm{F(x)}\asymp\eps(q).
\end{equation}
The first comparison follows from analytic reconstruction of the normals. The second uses zero incidence and gauge errors and the factor $(\ell_e(q)+\ell_e(p))/2$, bounded above and away from zero.

\section{Reduction and transverse control}
The following elementary estimate explains why testing the reduced equations is sufficient even for configurations off the implicit graph.

\begin{lemma}\label{reduce}
Let $F:(\R^n,0)\to(\R^m,0)$ be analytic with Jacobian $J$ of rank $r$. Write $x=Uz+w$, with $U$ a basis map onto $\ker J$ of positive dimension and $w$ in a complement $X$. Choose invertible row operations $T=(L^T,S^T)^T$ with $L$ having $r$ rows and $SJ=0$. Solve $LF(Uz+\phi(z))=0$ locally and put $G(z)=SF(Uz+\phi(z))$. If
\[
 G(z)=P_d(z)+O(\norm{z}^{d+1}),\qquad d\ge2,
\]
with $d$ an integer and $P_d$ continuous, homogeneous of degree $d$ and nonvanishing on the real unit sphere, then
\[
 \norm{F(x)}\asymp\norm{w-\phi(z)}+\norm{z}^d,\qquad
 \norm{F(x)}\ge c\norm{x}^d .
\]
\end{lemma}
\begin{proof}
Set $B=LJ|_X$. If $Bw=0$, then $TJw=0$ since $SJ=0$. Hence $w\in X\cap\ker J=\{0\}$. Both spaces have dimension $r$, so $B$ is invertible. In the coordinates $(z,w)\mapsto Uz+w$ and with output map $(B^{-1}L,S)$ the derivative is $(z,w)\mapsto(w,0)$. These changes preserve norm comparisons and leave the reduced component unchanged. The analytic implicit function theorem now shows that $\phi$ exists and is $O(\norm{z}^2)$. Put $x_0=Uz+\phi(z)$ and $\eta=x-x_0$. The map $x\mapsto(z,LF(x))$ has invertible derivative at zero. Its local inverse is Lipschitz on a smaller ball. Comparing $x$ and $x_0$ gives $\norm{\eta}\le a\norm{LF(x)}$. Compactness and the remainder estimate give $\norm{G(z)}\asymp\norm{z}^d$. Hence
\[
 c_0\norm{z}^d\le\norm{SF(x)}+b\norm{\eta}.
\]
This controls both terms by $\norm{F(x)}$. Conversely $\norm{F(x_0)}\le\norm{T^{-1}}\norm{G(z)}$ and $F$ is locally Lipschitz. Finally $\norm{x}\asymp\norm{z}+\norm{\eta}$ and $\norm{\eta}^d\le\norm{\eta}$ locally.
\end{proof}

To see the role of the correction, consider the two-variable model
\[
 F(z,w)=(w-z^2,zw).
\]
Its derivative has kernel the $z$-axis. On that axis the residual has order two. On the implicit graph $w=z^2$ the residual is $(0,z^3)$. A change $w=z^2+\eta$ can reduce the second entry, but the first entry then measures $\eta$ exactly. The lemma gives the same trade-off for several kernel coordinates.

A directional zero makes this test inconclusive. The argument does not infer a uniform bound from the absence of regular flexes of a given order.

\section{The cubic certificate}\label{cert}
Here $F(x)=Jx+\frac12 H(x,x)$ with constant symmetric Hessian $H$. Its edge rows pair the two edge differences by a dot product. The incidence rows pair the first vertex variation with the second normal variation and vice versa, adding the two products. Gauge rows have zero Hessian.

The computation can be reconstructed without a search over possible motions. First differentiate the incidence and length equations. Next solve for one displacement per quadratic monomial. Only then multiply the first and second corrections and project onto the four remaining equations.

Perform elimination over $K$ with free coordinates equal to $z$. Take $X$ to have these coordinates zero. The exact computation in gauge A yields rank 272, leaving four kernel and four cokernel coordinates. For $0\le i\le j<4$ solve and verify the ten identities
\[
 JW_{ij}=-H(U_i,U_j)/(1+\mathbf{1}_{i=j}),\qquad W_{ij}\in X .
\]
It follows that $G_2=0$ and $\phi_2(z)=\sum_{i\le j}W_{ij}z_i z_j$. The cubic part of $G$ is
\begin{equation}\label{cub}
 C(z)=S H(Uz,\phi_2(z)).
\end{equation}
Adding a kernel vector to a second-order correction leaves the projected cubic unchanged, by polarization of $SH(Uz,Uz)=0$. Thus all first-order velocities lift to order two. A third-order correction would be killed by $S$ after application of $J$, so a nonzero reduced velocity $v$ would require $C(v)=0$.

\begin{proposition}\label{rank}
The four components of $C$ have no common nonzero complex zero.
\end{proposition}
\begin{proof}
Let $R_j=K[z_0,z_1,z_2,z_3]_j$ be the homogeneous forms of degree $j$. Consider
\[
 R_6^4\longrightarrow R_9,\qquad (h_i)\longmapsto\sum_i h_i C_i .
\]
There are $4\binom{9}{3}=336$ products and $\binom{12}{3}=220$ target monomials. The supplement constructs the products as rows. The following are exact computational data. The second row is a separate calculation described in Appendix~\ref{alt}.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Gauge & Variables & Rank of $J$ & Prime & Image of $f$ & Minor mod prime\\
\midrule
A &276&272&109&11&108\\
B &207&203&1009&383&43\\
\bottomrule
\end{tabular}
\end{center}
Each minor uses 220 rows in the order recorded in \texttt{MINEURS.log}. In gauge A all rational denominators of the cubic coefficients are units modulo 109 and $11^2-11-1=109$. Thus evaluation is a homomorphism on $\mathbb Z[f,1/D]$ for the product $D$ of those denominators. Only the final coefficients are specialized. The determinant with image 108 cannot be zero in $K$. This one minor proves surjectivity. In particular every $z_i^9$ is in the ideal, proving the claim.
\end{proof}

Why use degree nine? For four cubic forms the classical Macaulay degree is $1+4(3-1)=9$. One can see why this is a useful scale in the diagonal example $z_i^3$. Every monomial of degree nine in four variables is divisible by some $z_i^3$, while $z_0^2z_1^2z_2^2z_3^2$ escapes at degree eight. For our actual forms the explicit rank computation supplies the proof. This rank argument needs no converse resultant theorem. Rank can drop on reduction, as happens at $f=23$ modulo 101 in gauge A, where the rank is 215. No conclusion of non-rigidity follows from such a drop.

\section{An exactly planar arc and sharpness}
\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{reduce} with $d=3$ using Proposition~\ref{rank}, and restrict to \eqref{physical}. This proves the uniform lower bound and local isolation. To see the consequence for continuous fixed-length motions, the times of congruence to the reference are closed by continuity of all pairwise distances. They are relatively open by first aligning a congruent representative with $p$ and reconstructing the nearby supports in the reference chart. Connectedness of the time interval gives congruence throughout.

For the other inequality fix $v\ne0$ and take the polynomial jet
\[
 x(t)=tUv+t^2\phi_2(v).
\]
Its residual is $O(t^3)$. Denote the provisional positions by $\widetilde q_i(t)$ and retain the 32 moving normals supplied by the jet. At each vertex stack its three incident normals as the rows of $M_i(t)$. With $\mathbf 1=(1,1,1)^T$, set
\[
 q_i(t)=M_i(t)^{-1}\mathbf 1,\qquad
 q_i(t)-\widetilde q_i(t)=-M_i(t)^{-1}
 (M_i(t)\widetilde q_i(t)-\mathbf 1).
\]
Every inverse is regular near zero. The parenthesis is the incidence error of the jet, so this correction is $O(t^3)$. It gives exact planarity for all small $t$, and strict support inequalities persist. The length errors remain $O(t^3)$.

The vertex velocity cannot vanish. Otherwise each normal velocity would be orthogonal to three independent positions on its facet by the linearized incidences. This would give $Uv=0$. The velocity satisfies the gauge and therefore cannot be a nonzero rigid motion. The gauge error after intersection is $O(t^3)$, so analytic realignment changes the positions by $O(t^3)$ as well. Hence $\delta(q(t))\asymp |t|$. The lower bound now gives $\eps(q(t))\asymp |t|^3$. For $\alpha>1/3$ a bound $\delta\le C\eps^\alpha$ would imply $|t|\le C'|t|^{3\alpha}$, a contradiction.

Taylor expansion and positive curvature give $E(q)-E(p)\asymp\eps(q)^2$. Take a small closed ball in the slice chart. Its boundary has positive minimum distance to the reference, so the small radial level sets inside are compact. The arc meets every sufficiently small positive radius by continuity. The uniform lower bound and the arc give the claimed minima. 
 
To identify the order, let $\psi$ parametrize the aligned slice analytically with $\psi(0)=p$. Its derivative is injective. Since the alignment attains the distance, Taylor expansion gives $\delta(\psi(z))\asymp\norm{z}$. The length measurements are analytic near zero because all reference lengths are positive. Their common fibre at the reference is locally a singleton. Put $H(z)=E(\psi(z))-E(p)$. Then
\[
 H(z)\ge c_1\norm{z}^{6}\quad\text{near zero},\qquad
 H(\gamma(t))\le c_2\norm{\gamma(t)}^{6}\quad(0\le t\le r).
\]
Here $\gamma$ is the realigned arc in chart coordinates. Indeed, its energy excess is $O(|t|^6)$ and its norm is comparable to $|t|$. Choose $r>0$ small enough for analyticity on a neighbourhood of the closed interval. Then $\gamma(0)=0$ and $\gamma(t)\ne0$ for $0<t\le r$. Thus the lower estimate holds throughout a neighbourhood and the upper estimate has a nonconstant analytic witness. By \cite[Definitions 2.5, 3.6 and 4.2, Section 9]{ght}, the tight growth order is six and the rigidity order is $6/2=3$ for these constrained measurements.
\end{proof}

\paragraph{Orders of jets.}
For a nonconstant analytic arc in the aligned slice or in analytic quotient coordinates, let $j$ be the finite order of its first nonzero displacement coefficient. A pure rigid motion becomes constant and has no such $j$. If the measurement errors vanish through degree $k$, then
\[
 c|t|^{3j}\le\eps(q(t))\le C|t|^{k+1}.
\]
Thus $(k+1)/j\le3$, with equality at $(1,2)$ on the constructed arc, in agreement with \cite[Theorem 4.1]{ght}. The upper bound of order six holds along the witness arc and for radial minima. A uniform dilation has energy growth of order two. The sharp inverse exponent for the energy excess itself is $1/6$.

\section{What a nearly flexible configuration looks like}\label{example}
Let $L$ be the common edge length. We use dimensionless root mean square quantities
\[
 D=\frac{\delta}{\sqrt{60}\,L},\qquad
 R=\frac{\eps}{\sqrt{90}\,L}.
\]
Take $v=(1,0,0,0)$ in gauge A, with the column convention of Appendix~\ref{alt}. The parameter $t$ depends on this choice. Both reported measurements are invariant under a common change of length units. The intervals below are rounded outwards.
\begin{center}
\begin{tabular}{ccc}
\toprule
$t$ & $10^3 D$ & $10^9 R$\\
\midrule
$1/1000$ & $[2.099998,2.100028]$ & $[15.75944,15.75946]$\\
$1/2000$ & $[1.049594,1.049599]$ & $[1.96769,1.96770]$\\
\bottomrule
\end{tabular}
\end{center}
These two configurations show the scale of the effect. The proof of optimality uses the whole analytic arc.

\paragraph{How the bounds are certified.}
Write $Y$ for the provisional positions on the quadratic jet and $q$ for the positions obtained by intersecting the planes. At both parameter values the code checks every incidence and strict support inequality over $K$. It verifies that $Y$ is centred and $S_Y=\sum_i p_iY_i^T$ is symmetric positive definite by its leading principal minors. Hence the identity rotation is optimal for $Y$: in an eigenbasis of $S_Y$, every diagonal entry of an orthogonal matrix is at most one, so the trace pairing is maximized at the identity. Distance to the orbit is 1-Lipschitz. Thus
\[
 \big|\delta(q)-\norm{Y-p}\big|\le\norm{q-Y}.
\]
For $R$ we enclose each positive length ratio by rational bisection on its square, then bound the sum of squared deviations from one. The tests compare elements of $K$ by the signs of $2a+b$ and $b$ and, when needed, the squares $(2a+b)^2$ and $5b^2$ for $a+bf$. No floating-point alignment is required.

\paragraph{A directional coefficient.}
Let $u$ be the vertex velocity on this arc and $c_e$ the coefficient of $t^3$ in the full squared length error of edge $e$. Since $u$ is already aligned, $\delta/|t|\to\norm{u}$. Dividing the squared length errors by the sum of the two lengths gives
\[
 \lim_{t\to0}\left(\frac{R}{D^3}\right)^2
 =\frac{600 L^2\sum_e c_e^2}{\norm{u}^6}.
\]
Exact comparison gives $1.701795<\lim_{t\to0}R/D^3<1.701796$. This coefficient is specific to the chosen arc. It is not a bound for all directions, nor does the calculation identify a minimizing arc.

\appendix
\section{Reproducing the certificate}\label{alt}
All paths below are relative to \texttt{anc/checks/}. Arithmetic uses $f^2=f+1$. The independent coordinates of the kernel are columns $271,272,274,275$ in A and $203,204,205,206$ in B, numbered from zero. Gauge A replays elimination on the right-hand sides. Gauge B reduces the augmented matrix $[J\mid I]$. Both compute the ten quadratic lifts and twenty cubic coefficient vectors over $K$.

In B, permute the last two axes of A and divide positions by $f^2$. The twelve old supporting normals are cyclic permutations of $(0,\pm1,\pm f)$. For every triple $A_1,A_2,C$ of pairwise dot product $f$, choose the omitted member $C$. Let $H'$ complete the other triple through $A_1,A_2$. With $Y=(A_1+A_2+H')/(3f+2)$, solve
\[
 A_1\cdot X=A_2\cdot X=1,\qquad C\cdot X=1-\tau(1-C\cdot Y).
\]
This cuts the original edge at the same fraction. Fix the first triangle by an oriented orthonormal frame on two sides. Remove its three lengths and reconstruct all triangular supports from their vertices. This leaves 57 moving vertices and 12 normals, with 87 edge and 120 incidence equations. Fixing the triangle is legitimate for fixed lengths, but would suppress three variable lengths in the stability problem. The main proof uses A throughout.

\paragraph{Minor convention.}
List monomials as nondecreasing index tuples in lexicographic order. Loop over sextuples first and then the component index from 0 to 3. Columns are nine-tuples. At step $j$ select the first remaining row with a nonzero entry in column $j$ after earlier eliminations, swap it into place and clear entries below. The pivot product is the determinant in the selected row order. The script \texttt{verifier.py} regenerates both lists. The ordered minors are computed from the exact cubics, independently of the original rank routines.

\paragraph{An explicit check on the arc.}
For $v=(1,0,0,0)$ in A, write $M_i=M_0+tM_1+t^2M_2$. Starting from $X_{-1}=0$, $X_0=M_0^{-1}\mathbf 1$, compute
$X_j=-M_0^{-1}(M_1X_{j-1}+M_2X_{j-2})$ for $j=1,2,3$.
The program \texttt{arc\_A.py} recovers the first two jet coefficients at all 60 vertices. The 90 squared length errors vanish through degree two and all 90 cubic coefficients are nonzero for this choice. For edge $(0,1)$ the cubic coefficient of the full squared length is
$-181579/19360+(356791/38720)f$.

\section{Direct plane check and scope of the bounds}
Multiplying the points of A by $2+f$ gives cyclic permutations and sign changes of
\[
 (0,1,1+3f),\qquad(1,1+f,2+2f),\qquad(1+f,2f,1+2f).
\]
The script \texttt{plans/plans.py} checks distances and support signs exactly over $K$. It then works modulo 1009 at $f=383$, using 96 normal coordinates, 90 squared lengths and six gauge rows. The intersection recurrence above yields rank 92 for the Jacobian. Finite differences of the projected cubic on sums of kernel vectors, divided by the factorials of repeated indices, give a degree-nine matrix of rank 220. This is a consistency check. The exact rank 92 follows also by eliminating the 180 incidence rows in A through the 60 invertible vertex blocks. Characteristic-zero quadratic vanishing is established before specialization in the main calculation.

For a conservative bound confined to B, let $M$ be its selected minor matrix and $N=76800M$. The entries of $N$ are in $\mathbb Z[f]$ and both embeddings are bounded in absolute value by $H=81523520$, as checked by \texttt{B/borne.py}. The nonzero algebraic norm of $\det N$ is an integer. The conjugate determinant is at most $220!H^{220}$ in absolute value. Cofactor bounds therefore give
\[
 \norm{M^{-1}}_\infty\le 76800(220!)^2 H^{439}=:B_0 .
\]
On the unit sphere some $|z_i|\ge1/2$, so the row representing $z_i^9$ gives $\norm{C(z)}_2\ge1/(512B_0)>2^{-14362}$ in these bases. This gives no explicit physical radius or calibrated physical stiffness.

\section{Verification and dependencies}
The article and the supplied checks contain all data needed for the computation. No companion manuscript, proprietary solver, online service or earlier release is needed. Run the scripts from \texttt{anc/checks/} with Python 3. For the main computation, run \texttt{python3 -I -B challenge.py} and compare its output with \texttt{challenge.log}. This path uses the Python standard library. The direct plane cross-check additionally uses NumPy.

\begin{center}
\small
\begin{tabular}{@{}p{.30\linewidth}p{.62\linewidth}@{}}
\toprule
Evidence & Scope and limitation\\
\midrule
\texttt{A/preuve.py}, \texttt{verifier.py} & Exact kernel, quadratic lifts and cubic coefficients. One nonzero modular minor suffices.\\
\texttt{arc\_A.py}, \texttt{challenge.py} & One arc, two finite parameter values, three mixed directions and intentionally corrupted controls. The rank argument covers all directions.\\
\texttt{B/controle.py}, \texttt{B/borne.py} & Alternative gauge and algebraic bound. No uniform physical radius.\\
\texttt{plans/plans.py} & A separate coordinate calculation with a modular rank check.\\
Lean 08--10 & Local stability, sharpness, radial minima and growth in a quotient chart. The numerical dimension count is proved on paper.\\
\bottomrule
\end{tabular}
\end{center}

Two negative controls test whether the computation can detect a mistake. Doubling the diagonal second-order corrections breaks the lift identities on the test directions. Removing every cubic monomial without $z_0$ forces a common factor. The image then lies in $z_0R_8$ of dimension 165, and the altered computation returns rank 165. These tests are diagnostic and play no role in the proof.

\subsection*{What the Lean certificate establishes}

The \href{https://github.com/cedredany-cyber/truncated-dodecahedron-rigidity/tree/ca39163ff3c6e156b60db3957c98e99147a785d9}{formal supplement on GitHub} (commit \texttt{ca39163ff3c6}) uses Lean 4.37.1. In the Lean project, \texttt{Challenge.lean} states the two target theorems with deliberate proof holes. The corresponding proofs in \texttt{Solution.lean} use \texttt{local08}, \texttt{bestExponent08}, \texttt{sharpAnalytic08} and \texttt{final10}. The two files must be elaborated separately. The following statements concern labelled vertices with moving supporting planes. The inequalities at nonincident vertices are strict throughout the local admissible space.

\paragraph{Geometry and sharpness.}
In the namespace \texttt{Cert.Geo}, \texttt{local08} proves the uniform cubic bound and local congruence at fixed lengths. The statements \texttt{sharpAnalytic08} and \texttt{bestExponent08} give the two-sided estimates on the exactly planar arc and the largest real inverse exponent. The radial result of \texttt{minima09}, restated in \texttt{profileCheck}, uses attained minima at every sufficiently small positive radius in each sufficiently small compact neighbourhood. It therefore includes existence on the levels in question.

\paragraph{A second choice of coordinates.}
The formal proof selects a representative by translating one anchor to its reference position and orthonormalizing three independent anchor differences. It sends this frame to the reference frame, including when a reflection is needed. Write $P$ for this operation. Recover a plane from three selected vertices on each face and intersect the incident triples of recovered planes. This analytic map $B$ fixes planar inputs locally. On displacements, $R=P\circ B\circ P$ is locally idempotent and constant on congruence classes. Its values on admissible inputs are congruent to their inputs. With $A=DR(0)$ we have $A^2=A$. The map
\[
 T(x)=x-R(x)+A(2R(x)-x)
\]
satisfies $DT(0)=I$ and $T\circ R=A\circ T$ locally. Its analytic inverse gives a chart on the range of $A$. The anchored representative need not minimize the distance. The comparison in \texttt{compare10} relates the chart norm to the minimum over the full isometry group.

\paragraph{Energy.}
The theorem \texttt{final10} constructs one finite-dimensional chart for all admissible potentials. It proves analyticity of the measurements and energy excess, isolation of the reference fibre and the two growth inequalities with exponent six. The separate check \texttt{fromMinimum} in \texttt{Lecture.lean} derives these inequalities from \texttt{final10} using the sum of the individual edge energies and a local minimum at each measured reference length. Stationarity follows from Fermat's theorem. Conversely, stationarity and positive second derivative give a strict local minimum. Identifying these conditions with the terminology of \cite{ght} is a mathematical interpretation.

\paragraph{Reduction and cubics.}
The theorem \texttt{Reduction10.article} proves Lemma~\ref{reduce} given the adapted linear isomorphisms and normalized derivative derived in its proof. It constructs the analytic implicit correction and assumes the stated homogeneous expansion. The theorem \texttt{ComplexTen.cubic\_zero} proves the common-zero assertion of Proposition~\ref{rank} for the explicit cubics by factorization. The real projection uses a common nonzero scale factor of $1920$. An external coefficient check reconstructs the $4\cdot20$ coefficient pairs from the real certificate and compares both scalar versions. The formal factorization proof avoids the modular rank calculation. It makes no claim about complex realizations of the full geometric system.

\clearpage
\subsection*{Why the complex factorization works}
The algebraic alternative to the rank calculation is short after a change of variables. The identities in \texttt{Bridge10.lean} give five linear forms $x_i$ with sum zero from which the original four variables can be recovered. At a common zero of the cubics all five values have the same image under
\[
 x\longmapsto x^3-qx,\qquad
 q=\kappa\sum_{i=1}^{5}x_i^2,\qquad
 \kappa=\frac{17795+2211f}{60745}.
\]
There are at most three distinct values. For two distinct values $a,b$, subtraction gives $q=a^2+ab+b^2$. If the multiplicities are $1+4$ or $2+3$, centring gives $a=-4b$ or $a=-3b/2$, respectively. Substitution forces $\kappa=13/20$ or $7/30$.

With three distinct values, their unweighted sum is zero by the missing quadratic term. Comparing with the weighted sum shows that the triply occurring value is zero for multiplicities $3+1+1$, and the singly occurring value is zero for $2+2+1$. The other two values are $b,-b$ with $b\ne0$, so $q=b^2$. The sum of squares is then $2b^2$ or $4b^2$, forcing $\kappa=1/2$ or $1/4$. These computations use no positivity of complex squares. Since $\kappa$ is irrational, only a single value is possible. Centring makes it zero, and linear recovery gives the desired conclusion.

\section*{Contributions and computational methods}
Daniel Kanaan selected the problem, directed the investigation and requested critical checks. OpenAI's ChatGPT and Codex developed the mathematical arguments, wrote the computational certificates and Lean proofs, checked the statements against the mathematics and drafted the manuscript. The text is primarily AI-generated. The semantic check is an internal AI review of the same proof development. The modular sources compiled locally. Comparator matched both statements and checked the axiom lists on local exports. The separate checker \texttt{con-ron} accepted the two exported targets in verified mode. On 3 January 2027 the full Palomar mechanical preflight passed for Lean commit ca39163ff3c6. Both con-ron in verified mode and nanoda accepted the export. No human peer review, registry verification or claim of priority is implied.

\end{document}